\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{microtype}
\usepackage[unicode,hidelinks]{hyperref}

\def\papertitle{Relative-Error Gaussian Kernel Density Estimation via Random Fourier Features}
\hypersetup{pdftitle=\papertitle}
\hypersetup{pdfauthor={Michael Kapralov, Ekaterina Kochetkova, and Boris Prokhorov}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\kde}{\widehat\mu}
\newcommand{\Wbar}{\overline W}
\begin{document}
\hypersetup{pageanchor=false}
\begin{titlepage}
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
\vspace*{0.48in}
\begin{center}
{\LARGE\bfseries Relative-Error Gaussian Kernel Density Estimation\\[5pt]
via Random Fourier Features\footnotemark\par}
\vspace{24pt}
\begin{tabular}{@{}c@{\hspace{.50in}}c@{\hspace{.50in}}c@{}}
\large Michael Kapralov & \large Ekaterina Kochetkova & \large Boris Prokhorov\\[4pt]
EPFL & EPFL & EPFL
\end{tabular}
\end{center}

\vspace{25pt}
\begin{center}\bfseries Abstract\end{center}
\begin{quotation}
\noindent
Charikar, Kapralov and Waingarten (SODA 2024) asked whether a polynomial-space data structure can estimate the Gaussian kernel density $\mu$ at a query point in $\R^d$ to relative error $\eps$ in time $\operatorname{poly}(d)/(\eps\mu^{0.99})$.

We give an affirmative answer with any fixed positive exponent in place of $0.99$. For every $0<\gamma\le1$, our data structure has expected query time
\[
             O_\gamma\!\left(\frac{1}{\eps\mu^\gamma}\right)
\]
using $(2n)^{O(1/\gamma^2)}$ preprocessing time and space for $n$ points. We suppress a linear factor in $d$. The construction requires neither $\eps$ nor $\mu$ in advance. The estimate has relative error at most $\eps$ with probability at least $0.99$ for each fixed query.

We draw $k$ data points by importance sampling and generate $k$ independent random features. For each point--feature pair, we use the point to correct the error in the feature's estimate of $\mu$. The corrected estimate is unbiased conditional on either member of the pair. Consequently, all $k^2$ estimates are pairwise uncorrelated, and averaging them reduces the variance by a factor of $k^2$.

We compute the average without enumerating the pairs. A short string of Fourier signs selects an entire sample, and a separate string specifies each feature. Given these strings, $k$ kernel evaluations and $k$ table lookups suffice. We control the variance at low densities by taking Fourier features of a fractional power of the Gaussian kernel.
\end{quotation}
\footnotetext{This version of the paper, including all the proofs, was prepared entirely by GPT-6.3. By the time GPT-6~Astra was released, the authors had been working on the problem for several years. While authors were studying the \emph{space} complexity of Gaussian kernel density estimation, GPT-5.6 proposed the correction in~\eqref{eq:pair}, which uses a single sampled point to estimate the error in the random feature approximation. GPT-6~Astra built on this idea to reduce the exponent of $1/\mu$ in the query time to an arbitrarily small positive constant.}
\end{titlepage}
\hypersetup{pageanchor=true}

\section{Introduction}

Let $P=(p_1,\ldots,p_n)$ be a nonempty sequence of points in $\R^d$. The Gaussian kernel density of $P$ at $q\in\R^d$ is
\[
  \mu=\mu_P(q)=\frac1n\sum_{i=1}^n K(p_i,q),
  \qquad K(p,q)=\exp\!\left(-\frac{\norm{p-q}_2^2}{2}\right).
\]
We wish to preprocess $P$ so that, given $q$ and $\eps$, we can return an estimate of $\mu$ to within a factor of $1\pm\eps$. A rescaling of $P$ and $q$ handles any fixed bandwidth.

Consider estimating $\mu$ by averaging the kernel values of uniformly sampled points. Since $0\le K\le1$, each sample has variance at most $\mu$. Thus $O(1/(\eps^2\mu))$ samples suffice for constant success probability. Two lines of work improve different parts of this bound. Hashing-based estimators~\cite{CS,CKNS} reduce the exponent of $1/\mu$ below one while retaining the quadratic dependence on $1/\eps$. Discrepancy methods~\cite{PT,Tai} give coresets of size linear in $1/\delta$ for additive error $\delta$, up to dimension and logarithmic factors. Even if we know $\mu$ to within a constant factor, setting $\delta$ on the order of $\eps\mu$ gives a cost proportional to $1/(\eps\mu)$.

Can one obtain linear dependence on $1/\eps$ and sublinear dependence on $1/\mu$ simultaneously? Charikar, Kapralov and Waingarten~\cite{CKW} did so for a class of smooth kernels. The Gaussian decays too quickly to meet their smoothness condition. For this kernel they asked whether polynomial space permits query time $\operatorname{poly}(d)/(\eps\mu^{0.99})$~\cite[\S1.1]{CKW}. We show that the exponent $0.99$ can be replaced by any fixed positive constant. We suppress a linear factor in $d$ throughout.

\begin{theorem}\label{thm:main}
For every $0<\gamma\le1$, there is a randomized data structure with preprocessing time and space $(2n)^{O(1/\gamma^2)}$ that, given $q\in\R^d$ and $0<\eps<1/4$, returns an estimate $\kde$ in expected time
\begin{equation}\label{eq:time}
      O\!\left(\min\left\{n,\frac{1}{\gamma^2\eps\mu^\gamma}\right\}\right).
\end{equation}
For each fixed $(q,\eps)$ independent of the preprocessing randomness, with probability at least $0.99$ both $|\kde-\mu|\le\eps\mu$ and the time bound~\eqref{eq:time} hold. The worst-case query time is $O(n)$.
\end{theorem}

For instance, suppose the sum of the kernel values is of constant order, so $\mu=\Theta(1/n)$. At relative error $\eps=n^{-3/4}$, the factor $1/\eps^2$ alone is $n^{3/2}$. Taking $\gamma=1/8$ in Theorem~\ref{thm:main} gives query time $O(n^{7/8})$. More generally, for $\mu=n^{-\alpha}$ and $\eps=n^{-\beta}$ with fixed $\alpha>0$ and $0<\beta<1$, the query time can be made $O(n^{\beta+\eta})$ for any fixed $\eta>0$.

\paragraph{Comparison with prior work.}
The degree of the space polynomial grows as $\gamma$ decreases. The hashing algorithms of Charikar, Kapralov, Nouri and Siminelakis~\cite{CKNS} use considerably less space. For $\mu=n^{-\Theta(1)}$ and $\eps=\Omega(1/\operatorname{polylog} n)$, they achieve query times $\widetilde O(\eps^{-2}\mu^{-1/4-o(1)})$ and $\widetilde O(\eps^{-2}\mu^{-0.173-o(1)})$ with data-independent and data-dependent hashing, respectively. Further tradeoffs appear in~\cite{KSW}. See also~\cite[\S3]{CF} for a discussion of the precision dependence in streaming attention.

\paragraph{Model.}
We charge one unit for storing a point, computing an inner product or evaluating the kernel. In scalar operations and words, all bounds acquire a factor of $O(d)$. We use real arithmetic with unit-cost comparisons, rounding, logarithms, exponentials and cosines. Preprocessing may draw independent uniform and standard normal random variables.

\subsection{Overview of the proof}\label{sec:overview}

Fix a query $q$. Write $K=(K_i)_{i=1}^n$ with $K_i=K(p_i,q)$, and let $\bar f=n^{-1}\sum_i f_i$ for a vector $f\in\R^n$. Suppose we have an unbiased random approximation $Y$ to $K$, so $\E Y_i=K_i$ for every $i$. We could estimate $\mu$ by $\bar Y$. What do we gain if we also evaluate the kernel at one sampled point?

Fix a sampling distribution $\nu$ with $\nu_i>0$ for every $i$. Draw $I\sim\nu$ independently of $Y$. We use $Y$ as a control variate~\cite{OGC}, adding to its mean an importance estimate of the residual
\begin{equation}\label{eq:pair}
                H(I,Y)=\bar Y+\frac{K_I-Y_I}{n\nu_I}.
\end{equation}
This estimate is unbiased even if we fix either argument. For fixed $Y$, the expected correction is $\mu-\bar Y$. For fixed $I$, the correction has mean zero and $\E\bar Y=\mu$.

Now draw $k$ indices $I_1,\ldots,I_k$ and $k$ features $Y^{(1)},\ldots,Y^{(k)}$, all independently. Form the $k\times k$ array with entries $H(I_\ell,Y^{(r)})$. Two entries in the same row share an index, but conditional on that index they are independent and both have mean $\mu$. The same argument applies to two entries in a column. Thus distinct entries are pairwise uncorrelated. If a single entry has standard deviation at most $B\mu$ for $B\ge1$, the average has standard deviation at most $B\mu/k$. Hence $k=O(B/\eps)$ suffices for constant success probability. The argument also applies conditionally on a randomly chosen $\nu$.

\paragraph{Computing a column at a time.}
A direct evaluation of the average would still take quadratic time in $k$. But each column uses the same $k$ exact kernel values. The only part of the column average that depends on its feature $Y$ is
\[
               \bar Y-\frac1k\sum_{\ell=1}^k
                                \frac{Y_{I_\ell}}{n\nu_{I_\ell}} .
\]
We make the sampling distribution depend on $q$ through $t$ bits and draw the entire sample in advance for each of the $2^t$ strings. If a feature also depends on $q$ through $t$ bits, we can tabulate the displayed difference for every pair of strings. This takes $4^t$ entries per column. A query computes the strings, evaluates $k$ kernels and reads $k$ entries in $O(kt)$ time.

\paragraph{Controlling the variance at low density.}
For the tables to have polynomial size, we can afford $t=O_\gamma(\log n)$ bits. How small can we make $B$ with this many bits? Ordinary Fourier features~\cite{RR} work well for additive error~\cite{Krs,MSW}, but a cosine feature has constant second moment even for arbitrarily small $K_i$.

Suppose for now that $\mu=2^{-j}$ is known and $1\le j=O(\log n)$. Consider a point with $K_i=\mu$. Increasing the Gaussian bandwidth by a factor of $\sqrt j$ replaces $K_i$ by $K_i^{1/j}=1/2$. At this bandwidth an average of $a$ independent Fourier features has relative variance $O(1/a)$. Multiplying $j$ independent such averages gives an unbiased estimate of $K_i$ with relative second moment
\[
                 (1+O(1/a))^j=\mu^{-O(1/a)}.
\]
An asymmetric Fourier feature~\cite{SJ} needs just one sign from the query, so $t=aj$ bits suffice. For sampling we need positive weights and can tolerate bias. Using $aj$ fresh signs, we estimate the same root, clip the estimate to $[1/2,1]$ and raise it to the $j$th power. This approximates the weights $\max\{K_i,\mu\}$, whose sum is at most $2n\mu$.

Proposition~\ref{prop:fixed} gives $B\le 2\exp(O(j/a))$. Since $t=aj$ and $j=\log_2(1/\mu)$, choosing $a$ sufficiently large in terms of $\gamma$ gives $Bt=O_\gamma(\mu^{-\gamma})$. The query time is then $O(Bt/\eps)$, as desired. Section~\ref{sec:query} removes the assumptions on $\mu$ by testing a sequence of density scales.

\section{Estimating the residual}\label{sec:residual}

Fix a positive probability vector $\nu$ on $[n]=\{1,\ldots,n\}$ and a square-integrable random vector $Y$ with $\E Y=K$. Draw $k$ independent indices from $\nu$ and, independently, $k$ copies of $Y$. Our estimator is
\begin{equation}\label{eq:estimator}
       \kde=\frac1{k^2}\sum_{\ell=1}^k\sum_{r=1}^k H(I_\ell,Y^{(r)}).
\end{equation}

\begin{lemma}\label{lem:residual}
The estimator~\eqref{eq:estimator} has mean $\mu$ and variance
\begin{equation}\label{eq:var}
 \Var(\kde)=\frac1{k^2}
 \left(\frac1{n^2}\sum_{i=1}^n\frac{\Var(Y_i)}{\nu_i}
                      -\Var(\bar Y)\right).
\end{equation}
\end{lemma}
\begin{proof}
By~\eqref{eq:pair}, $\E[H\mid I]=\E[H\mid Y]=\mu$. For two entries sharing an index, conditioning on that index gives expected product $\mu^2$ by independence of the two features. The same holds for a shared feature, and disjoint pairs are independent. Hence $\Var(\kde)=\Var(H)/k^2$. Now
\[
 \Var(H\mid Y)=
       \frac1{n^2}\sum_i\frac{(K_i-Y_i)^2}{\nu_i}-(\mu-\bar Y)^2 .
\]
Taking expectations gives the claim.
\end{proof}

By Cauchy--Schwarz, when all variances are positive the sum in~\eqref{eq:var} is minimized by taking $\nu_i$ proportional to the standard deviation of $Y_i$. We will use approximate weights. It suffices to control the sum in expectation, even if some individual probabilities are poorly estimated.

\paragraph{Precomputing the correction.}
Write $Sf=k^{-1}\sum_{\ell=1}^k f_{I_\ell}/(n\nu_{I_\ell})$ for the importance estimate of $\bar f$. Summing~\eqref{eq:pair} down each column gives
\[
              \kde=SK+\frac1k\sum_{r=1}^k
                       \big(\overline{Y^{(r)}}-S Y^{(r)}\big).
\]
Suppose the sampling rule and the features admit representations
\[
            \nu=\nu(u(q)),\qquad
            Y^{(r)}=D_r(v_r(q)),\qquad
            u(q),v_r(q)\in\{-1,1\}^t.
\]
Once we have fixed the random maps, the vectors $\nu(u)$ and $D_r(v)$ can be computed from $P$ and the indicated strings alone. For each $u$ we draw $k$ indices from $\nu(u)$ with replacement using fresh randomness. We store the sampled points and their weights. Denote the corresponding functional by $S_u$. For every $r\in[k]$ and every pair $u,v$, store
\begin{equation}\label{eq:table}
              T_r(u,v)=\overline{D_r(v)}-S_u D_r(v).
\end{equation}
Given $q$, compute its strings and return
\begin{equation}\label{eq:lookup}
                  S_u K+\frac1k\sum_{r=1}^k T_r(u,v_r).
\end{equation}
The sample in $S_u K$ must be the one used in every entry~\eqref{eq:table} at $u$. For fixed $q$, conditioning on the random map defining the sampling distribution fixes $u$ and $\nu(u)$. The selected indices are still independent draws from $\nu(u)$. If the feature maps are independent of this map and the draws, Lemma~\ref{lem:residual} therefore applies conditionally.

\begin{lemma}\label{lem:cost}
Suppose each map from queries to strings can be generated, stored and evaluated at cost $O(t)$, and each vector $\nu(u)$ or $D_r(v)$ can be formed in $O(nt)$ time. Then~\eqref{eq:lookup} can be evaluated in $O(kt)$ time with $O(kt4^t)$ space and $O(nkt4^t)$ preprocessing time.
\end{lemma}
\begin{proof}
We store each table as a binary tree of depth $2t$. Computing the strings and performing the lookups takes $O(kt)$ time, and $S_u K$ requires $k$ kernel evaluations. The tables have $O(k4^t)$ entries in all. The samples occupy $O(k2^t)$ words, and the maps for computing the strings use $O(kt)$ words.

For any $u$ we can draw the $k$ indices in $O(nk)$ time by scanning cumulative probabilities. Let $N_i(u)$ be the multiplicity of $i$ in this sample. Form the vector
\[
                  b_i(u)=\frac1n-\frac{N_i(u)}{kn\nu_i(u)} .
\]
Now $T_r(u,v)=\ip{b(u)}{D_r(v)}$. Once we have formed $b(u)$, the time per table entry is $O(nt)$, even if $k>n$. We discard the temporary vectors after preprocessing.
\end{proof}

\section{Fourier features at a fixed density scale}\label{sec:fourier}

Fix positive integers $j$ and $a$. Let $\lambda=2^{-j}$ and $t=aj$. We make no assumption about the relation between $\mu$ and $\lambda$. Write
\[
       z_i=K_i^{1/j},\qquad W_i=\max\{K_i,\lambda\}
                  =\max\{z_i,1/2\}^j .
\]
The floor $\lambda$ lets us treat small kernel values additively. Suppose $\E Y_i^2\le C W_i^2$. If we could take $\nu_i=W_i/(n\Wbar)$, Lemma~\ref{lem:residual} would give
\[
     \Var(\kde)\le\frac{C}{k^2n^2}\sum_i\frac{W_i^2}{\nu_i}
     =\frac{C}{k^2}\Wbar^{\,2}
     \le\frac{C}{k^2}(\mu+\lambda)^2 .
\]
We construct a feature with $C=\exp(O(j/a))$ and show that estimating the weights costs a further factor of $\exp(O(j/a))$ in the variance. We use the same one-bit primitive for both tasks.

\subsection{A one-bit estimate of the root}\label{sec:sign}

The function $K^{1/j}$ is itself a Gaussian kernel. We use an asymmetric version of the random Fourier features of Rahimi and Recht~\cite{RR}, due to Schellekens and Jacques~\cite[Eq.~(37)]{SJ}. Draw $g\sim N(0,I_d/j)$ and $\theta$ uniformly from $[0,2\pi)$, independently, and let
\[
 A_i=\frac{\pi}{2}\cos(\ip{g}{p_i}+\theta),
 \qquad \sigma(q)=\sgn\cos(\ip{g}{q}+\theta),
 \qquad X_i=A_i\sigma(q).
\]
Take $\sgn(0)=1$. Only the sign depends on the query. We have
\begin{equation}\label{eq:row}
               \E X_i=z_i,\qquad
               \E X_i^2=\frac{\pi^2}{8},\qquad
               |X_i|\le\frac{\pi}{2}.
\end{equation}
Indeed, conditional on $g$, the phase $U=(\ip{g}{q}+\theta)\bmod 2\pi$ is uniform. Expanding the cosine in $A_i$ and using $\E|\cos U|=2/\pi$ and $\E[\sin U\sgn(\cos U)]=0$ gives $\E[X_i\mid g]=\cos\ip{g}{p_i-q}$. The Gaussian characteristic function gives the first identity in~\eqref{eq:row}. The second follows by averaging $\cos^2$ over the phase.

A string of length $t$ consists of the signs from $t$ independent pairs $(g_s,\theta_s)$. Write $A_{si}$ for the coefficient of point $i$ in row $s$. We draw one set of rows for the sampling distribution and a fresh set for each of the $k$ copies of $Y$. Within a set, all points use the same rows.

\subsection{The random approximation}

Partition the $t$ rows into $j$ blocks $B_1,\ldots,B_j$ of size $a$. For a string $v\in\{-1,1\}^t$ define
\begin{equation}\label{eq:feature}
 D_i(v)=\prod_{b=1}^j\left(\frac1a\sum_{s\in B_b} A_{si}v_s\right).
\end{equation}
Let $Y_i=D_i(v(q))$ for the string of query signs. Using disjoint blocks gives an unbiased product, as in~\cite{KK}. Taking the $j$th power of one average would leave a bias even as $k$ grows.

\begin{lemma}\label{lem:feature}
For every $i$,
\[
       \E Y_i=K_i,\qquad
       \E Y_i^2\le W_i^2\exp\!\left(\frac{\pi^2j}{2a}\right).
\]
\end{lemma}
\begin{proof}
By~\eqref{eq:row} each block average has mean $z_i$ and variance $(\pi^2/8-z_i^2)/a$. Independence gives $\E Y_i=z_i^j$ and
\[
   \E Y_i^2
      =\left(z_i^2+\frac{\pi^2/8-z_i^2}{a}\right)^j
      \le \max\{z_i,1/2\}^{2j}
               \left(1+\frac{\pi^2}{2a}\right)^j .
\]
The claim follows from $1+x\le e^x$.
\end{proof}

\subsection{The sampling distribution}

For sampling, we take a single average over all $t$ rows and clip it to $[1/2,1]$ before raising it to the $j$th power. Writing $c(x)=\min\{1,\max\{1/2,x\}\}$, put
\begin{equation}\label{eq:proposal}
  \widehat z_i(u)=\frac1t\sum_{s=1}^t A_{si}u_s,\qquad
  w_i(u)=c(\widehat z_i(u))^j,\qquad
  \nu_i(u)=\frac{w_i(u)}{\sum_l w_l(u)} .
\end{equation}
\begin{lemma}\label{lem:weights}
For the string $u$ of sampling signs at any fixed query,
\[
       \E\left[\frac1{n^2}\sum_i\frac{W_i^2}{\nu_i(u)}\right]
          \le \Wbar^{\,2}\exp\!\left(\frac{2\pi^2j}{a}\right).
\]
\end{lemma}
\begin{proof}
Let $\alpha_i=W_i/\sum_l W_l$ and $R_i=w_i/W_i$. Dividing by $\Wbar^{\,2}$ gives
\[
  \sum_i\frac{\alpha_i^2}{\nu_i(u)}
    =\left(\sum_i\alpha_iR_i\right)
     \left(\sum_i\alpha_iR_i^{-1}\right)
    \le\sum_i\alpha_i\cosh(2\log R_i).
\]
Here we used $2xy\le x^2+y^2$, convexity of the square and $2\cosh(2\log r)=r^2+r^{-2}$.

Since $\log c$ is $2$-Lipschitz, $|\log R_i|\le 2j|\widehat z_i-z_i|$. By~\eqref{eq:row}, $\widehat z_i$ averages $t$ independent variables of mean $z_i$ in an interval of length $\pi$. Hoeffding's lemma~\cite{Hoeffding} gives $\E\exp(s(\widehat z_i-z_i))\le\exp(\pi^2s^2/(8t))$. For completeness, for a variable in an interval of length $\pi$, the second derivative of its log moment generating function is a variance under exponential tilting, hence at most $\pi^2/4$. Integrating twice for a centered variable and using independence gives the stated bound. Averaging at $s=\pm 4j$ yields
\[
  \E\cosh(2\log R_i)
      \le \E\cosh\big(4j(\widehat z_i-z_i)\big)
      \le \exp(2\pi^2j/a).
\]
Summing with weights $\alpha_i$ proves the lemma.
\end{proof}

\subsection{Combining the estimates}

\begin{proposition}\label{prop:fixed}
For positive integers $j,a,k$, there is an unbiased estimator of $\mu$ with
\begin{equation}\label{eq:mse}
      \E(\kde-\mu)^2\le
      \frac{(\mu+2^{-j})^2}{k^2}\exp(25j/a).
\end{equation}
For $t=aj$ it uses $O(kt)$ query time, $O(kt4^t)$ space and $O(nkt4^t)$ preprocessing time.
\end{proposition}
\begin{proof}
Generate $k+1$ independent sets of $t$ Fourier rows as in Section~\ref{sec:sign}. Use the first to construct $\nu(u)$ by~\eqref{eq:proposal} and the other $k$ to construct the vectors $D_r(v)$ by~\eqref{eq:feature}. Build the tables~\eqref{eq:table} and use~\eqref{eq:lookup} to answer the query.

Conditional on the sampling rows, the estimator has mean $\mu$ and, by Lemmas~\ref{lem:residual} and~\ref{lem:feature}, variance at most
\[
             \frac{\exp(\pi^2j/(2a))}{k^2n^2}
                    \sum_i\frac{W_i^2}{\nu_i(u)}.
\]
Apply Lemma~\ref{lem:weights} and use $\Wbar\le\mu+2^{-j}$ and $5\pi^2/2<25$. Each string takes $t$ inner products and each vector takes $O(nt)$ operations to form. Lemma~\ref{lem:cost} gives the stated costs.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:query}

We start with an error guarantee at a prescribed scale, allowing an additive term as in~\cite[Theorem~13]{CKW}. We will apply it to a sequence of decreasing scales. At smaller scales a query takes longer, so we choose the sample sizes to make the failure probabilities decrease faster than the query costs grow.

\begin{lemma}\label{lem:scale}
Let $h=\lceil1/\gamma\rceil$. At scale $2^{-j}$ take $a=80h$ and any integer
\[
                    k\ge \frac{128}{\eps}\,2^{3j/(4h)}.
\]
Then the estimator of Proposition~\ref{prop:fixed} satisfies
\begin{equation}\label{eq:tail}
    \Pr\left[\,|\kde-\mu|>\frac{\eps}{8}(\mu+2^{-j})\,\right]
                       \le \frac1{256}\,2^{-j/h}.
\end{equation}
\end{lemma}
\begin{proof}
Since $25/80<(\log 2)/2$, the exponential in~\eqref{eq:mse} is at most $2^{j/(2h)}$. Substituting the bound on $k$ and applying Chebyshev's inequality gives~\eqref{eq:tail}.
\end{proof}

If both $\eps$ and a scale $\lambda\in(0,1]$ are given at preprocessing time, take $j=\max\{1,\lceil\log_2(1/\lambda)\rceil\}$ and the smallest allowed $k$. The error is at most $\eps(\mu+\lambda)/8$ with probability greater than $0.99$. In particular, the promise $\mu\le\lambda\le4\mu$ used in~\cite{CKNS} suffices for relative error. The query time is
\[
 O\!\left(\frac{hj}{\eps}2^{3j/(4h)}\right)
    =O\!\left(\frac{h^2}{\eps\lambda^\gamma}\right),
\]
since $x2^{-x/4}=O(1)$ for $x=j/h$. The space and construction time are $\eps^{-1}(2/\lambda)^{O(h)}$ and $n\eps^{-1}(2/\lambda)^{O(h)}$, respectively.

\paragraph{Preprocessing for unknown density.}
We use successively smaller guesses for the density~\cite{CS,CKNS}. The error guarantee~\eqref{eq:tail} allows the guesses to be spaced a factor of $2^{4h}$ apart. At level $\ell\ge1$ set
\[
 j_\ell=4h\ell,\qquad \lambda_\ell=2^{-j_\ell},\qquad
 t_\ell=80h j_\ell,\qquad k_\ell=b\,8^\ell ,
\]
where $b=2^s$ for an integer $s\ge0$. For each pair $(\ell,b)$ with $t_\ell k_\ell<n$, build the structure of Proposition~\ref{prop:fixed} with $(j,a,k)=(j_\ell,80h,k_\ell)$. Retain $P$ for exact evaluation. There are $O(\log^2(2n))$ pairs and $t_\ell=O(h^2\log(2n))$ for every stored pair. Thus the total preprocessing time and space are $(2n)^{O(h^2)}$.

\paragraph{Query.}
Choose the least power of two $b\ge128/\eps$. Visit the levels in increasing order, starting at $\ell=1$. If $t_\ell k_\ell\ge n$, evaluate $\mu$ exactly and stop. Otherwise obtain the estimate $M_\ell$ at $(\ell,b)$ and return it if $M_\ell\ge\lambda_\ell/2$. If the test fails, proceed to the next level.

\paragraph{Correctness.}
Fix $q$ and $\eps$. Call a stored estimate good if
\[
                  |M_\ell-\mu|\le\frac{\eps}{8}(\mu+\lambda_\ell).
\]
Since $2^{3j_\ell/(4h)}=8^\ell$, Lemma~\ref{lem:scale} bounds the probability of a bad estimate by $16^{-\ell}/256$. The probability that any stored level for this $b$ is bad is at most $\sum_{\ell\ge1}16^{-\ell}/256=1/3840$.

If a good estimate passes the test, then $\mu\ge\lambda_\ell/3$, since otherwise $M_\ell\le\mu+(\mu+\lambda_\ell)/32<\lambda_\ell/2$. Its error is therefore at most $\eps\mu/2$. Conversely, if $\mu\ge\lambda_\ell$, every good estimate passes. It follows that on the same event the algorithm returns a correct answer by level
\[
             \ell_*=\max\{1,\lceil\log_2(1/\mu)/(4h)\rceil\}.
\]

\paragraph{Query time.}
The costs $t_\ell k_\ell$ grow by a factor of at least eight at each step. Hence the total cost of all table queries is $O(n)$, even if we eventually scan $P$. The choice of $b$ can be made by doubling, stopping for an exact scan as soon as the first level would be too expensive.

The cost at level $\ell$, including a possible scan, is at most $O(h^2\ell\,8^\ell/\eps)$. Thus the cost through level $\ell_*$ is at most
\[
         O\!\left(\frac{h^2}{\eps}\,\ell_*8^{\ell_*}\right)
         =O\!\left(\frac{h^2}{\eps}\,16^{\ell_*}\right)
         =O\!\left(\frac{h^2}{\eps\mu^\gamma}\right),
\]
where $16^{\ell_*}\le16\mu^{-1/h}$ and $1/h\le\gamma$. This proves the joint probability bound. For $\ell>\ell_*$, reaching level $\ell$ requires a bad estimate at level $\ell-1$. The expected cost of all such levels is therefore bounded by
\[
            O\!\left(\frac{h^2}{\eps}
             \sum_{\ell>\ell_*}\ell\,8^\ell\,16^{-(\ell-1)}\right)
             =O(h^2/\eps).
\]
This completes the proof of Theorem~\ref{thm:main}.

\paragraph{Dimension reduction.}
In the regime of~\cite[Remark~1]{CKNS}, one can reduce the dimension to $\operatorname{polylog} n$ before building the structure. Suppose $\eps\ge\eps_0=1/\operatorname{polylog} n$ and $\mu\ge\mu_0=n^{-O(1)}$. Put $L=\log(32/(\eps_0\mu_0))$. For a fixed query, a Johnson--Lindenstrauss projection~\cite{DG} to $O((L/\eps_0)^2\log(2n))$ dimensions preserves the $n$ squared distances to relative error $\eps_0/(32L)$ except with probability at most $1/(1000n^2)$. If $\norm{p_i-q}_2^2/2\le2L$, this changes $K_i$ by at most $\eps_0 K_i/8$. Otherwise both kernel values are at most $e^{-L}$. The density changes by at most $\eps\mu/4$, so it suffices to use precision $\eps/2$ and independent randomness in the projected space. Projecting $q$ takes $d\operatorname{polylog} n$ time. The worst-case scan bound controls the expected cost if the projection fails.

\end{document}